\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\Ber}{\operatorname{Ber}}
\newcommand{\e}{\mathrm e}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\M}{\mathcal M}
\newcommand{\Prob}{\mathbb P}
\newcommand{\eps}{\varepsilon}

\hypersetup{pdftitle={The sharp total variation bound for Bernoulli homogenization},pdfauthor={Christopher D. Long}}
\title{The sharp total variation bound\\for Bernoulli homogenization}
\author{Christopher D. Long}
\date{15 December 2026}
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\maketitle
\begin{abstract}
Replacing the parameters of each of two Bernoulli products by their
respective averages increases total variation by a factor of at most
$9/8$. This proves a conjecture of Kontorovich. The factor is sharp
in dimension two and is never attained at positive distance.
For the first and last count thresholds we find the exact constant
in every dimension. This gives the sharp three-coordinate constant
in terms of the tribonacci constant. For interior thresholds we
delete a random coordinate and compare two adjacent atoms of the
remaining count with those of just two binomial laws.
A test supported on the empty set and singletons yields stability
at the extreme thresholds. Given a lower law and a larger mean count
at most one, we identify the unique closest product with that count.
\end{abstract}

\section{Homogenization}
Let $P_p=\bigotimes_{i=1}^n\Ber(p_i)$ for $p\in[0,1]^n$.
We normalize total variation by $\TV(P,Q)=\sup_A|P(A)-Q(A)|$.
Equivalently, it is the largest difference of expectations of a
test with values in $[0,1]$. Given two parameter vectors $p,q$, write
\[
 V=\TV(P_p,P_q),\qquad
 d_n(a,b)=\TV(\Bin(n,a),\Bin(n,b)),\qquad
 H=d_n(\bar p,\bar q),
\]
where bars denote arithmetic means. The count is sufficient within
a homogeneous product, so $H$ is the total variation after replacing
the entries of each vector by their average. The ratio $H/V$ can
exceed one. How large can it be?

\begin{theorem}[Sharp product comparison]\label{P}
For every $n\ge1$ and $p,q\in[0,1]^n$,
\[
                       V\ge\tfrac89 H .
\]
The inequality is strict when $H>0$. The constant $8/9$ is optimal
already in dimension two. In dimension three the optimal lower
bound for $V/H$ is
\[
 c_*=\frac{(1-\tau)^2}{(1-2\tau^2)(1-2\tau/3)^2}
     =0.92495234653856\ldots,\qquad
 \tau=\frac{1-\mathcal T^{-1}}2 ,
\]
where $\mathcal T>1$ is the root of $\mathcal T^3=\mathcal T^2+\mathcal T+1$.
\end{theorem}

Kontorovich \cite[Theorem~1.5 and the remarks on pp.~3--4]{K}
proved that $V/H$ has a positive universal lower bound and gave
the two-coordinate example forcing the constant to be at most
$8/9$. He conjectured that this example is sharp. His subsequent
work gives a constant greater than $.1489$ on arbitrary measurable
spaces \cite[Theorem~4]{Kgeneral} and places total variation in a
general theory of $f$-divergence homogenization \cite[Section~7.3]{Klocal}.
For comparison, a five-outcome construction in
\cite[Theorem~4.1]{EP} gives a ratio approaching $9/14$.

In a related problem, Kontorovich and Roberts
\cite[Theorem~1.1 and Corollary~1.2]{KR} prove that the overlap
$1-H$ after pooling homogeneous blocks is at least the product of
the block overlaps. Their theorem settles the pooling question on
p.~4 of \cite{K}. Our proof of Theorem~\ref{P} is independent of
that comparison.

Earlier work on ordered Bernoulli products \cite{L} minimizes
the distance at fixed total gap. Here the comparison law depends on
both means. At the first threshold the key is to generate the upper
sample by adding an independent set of successes to the lower one.
A test supported on the empty set and singletons then gives a
one-variable minimization. The sparse tests and the infinitesimal
optimization go back to \cite{M}. For a different use of singleton
probabilities when all parameters are at most $1/(2n)$, see
Avital, Kontorovich and Salafatinos \cite[Theorem~1.2]{AKS}.

For interior thresholds, differentiation along the line from $q$ to
$p$ replaces a tail difference by an average of atom probabilities
after a random deletion. The count after deletion is again a sum
of independent Bernoullis in distribution. Lemma~\ref{adj} reduces
the optimization of a weighted pair of adjacent atoms to two
explicit candidates. The weight must work along the whole line,
since the test is fixed before observing the data.

The proof of Theorem~\ref{P} occupies Sections~\ref{outer}--\ref{second}.
We deal with the extreme thresholds first, develop tests for interior
thresholds and then treat the central ranks and the second rank
separately. Section~\ref{stability} returns to the sparse test.
It describes near equality at the extreme thresholds and reduces
minimization at two prescribed mean counts $0\le y<x\le1$ to a
finite list of $O(n^2)$ candidates.

\paragraph{Arithmetic conventions.}
Finite decimals in inequalities are rationals. All numerical
bounds below use elementary inequalities and polynomial expansions.
For example, on $0\le u\le5$ the degree-$26$ Taylor sum for
$\exp u$ has error at most $5u^{27}/(4\cdot27!)$ by the geometric
series. We give the substitutions for the longer sign checks.

\subsection{Reductions}

Exchange the laws so that $x=\sum p_i\ge y=\sum q_i$ and put
$\Delta=x-y$. When $\Delta>0$, let $r$ be a threshold at which the event
of at least $r$ successes realizes $H$. Write $k=r-1$, $j=n-r$.

Let $b_{m,i}(u)=\binom mi u^i(1-u)^{m-i}$ and
$T_{m,r}(u)=\Prob\{\Bin(m,u)\ge r\}$. By the monotone likelihood ratio property,
an optimal threshold exists. With $m=n-1=k+j$,
\begin{equation}\label{kernel}
 H=T_{n,r}(x/n)-T_{n,r}(y/n)=\int_y^x\chi(s)\dd s,
 \qquad \chi(s)=b_{m,k}(s/n),\quad \gamma=H/\Delta .
\end{equation}
For the threshold formula see also \cite[Proposition~2.3, (2.17)]{AJ}.
Optimality implies $b_{n,k}(x/n)\le b_{n,k}(y/n)$ and
$b_{n,k+1}(x/n)\ge b_{n,k+1}(y/n)$. At an interior threshold
these imply $x>k$ and $y<k+1$.

Zero total gap is immediate. For the product bound assume $p_i\ge q_i$.
Indeed use independent channels with success probabilities
$t_i X_i+(1-t_i)q_i$, where $t_i=0$ on nonpositive gaps and a
common $t_i\in[0,1]$ on positive gaps gives $\sum t_i(p_i-q_i)=\Delta$.
This preserves both means and cannot increase $V$.

We use Hoeffding's comparison \cite[Theorem~4]{Hoeffding}, also stated in \cite[Theorem~2.1(1)]{TT}. A sum of independent
Bernoullis of mean $s$ has CDF at integer $i$ at most the matching
binomial CDF for $i\le s-1$, and at least that CDF for $i\ge s$.
Hence $y\le k$, $x\ge k+1$ give $V\ge H$.

In the remaining interior cases, reflection (complement and exchange)
interchanges $k,j$ and allows us to assume
\begin{equation}\label{strip}
                             k<y<k+1 .
\end{equation}
Indeed if $x<k+1$, the reflected lower mean is $n-x\in(j,j+1)$.

\section{The two extreme thresholds}\label{outer}
By reflection it suffices to treat at least one success. Write
\[
 A_m(x)=(1-x/m)_+^m,\qquad D_m(x,y)=A_m(y)-A_m(x)\qquad (x\ge y\ge0).
\]
The case $n=1$ is immediate.

\subsection{The optimal extreme threshold bound}\label{twoext}
In this subsection only, let $k=n-1\ge1$. For $0\le z<1$ put
\[
 R_n(z)=\frac{(1-z/k)^k}{(1-z^2/k)(1-z/n)^k},
 \qquad \rho_n=\min_{0\le z<1}R_n(z).
\]
\begin{theorem}\label{exact}
For $n\ge2$ and $x>y$,
\[
 V>\rho_n\max\{D_n(x,y),D_n(n-y,n-x)\}.
\]
The bound is sharp even when the maximizing tail gives $H$.
The constants increase strictly to one, with $\rho_2=8/9$
and $\rho_3=c_*$.
\end{theorem}

Assume coordinatewise order and first let $y<1$.
Let $a=\min q_i$, $s_i=(q_i-a)/(1-a)$,
$z=\sum s_i\le y$ and $\delta=\Delta/(1-a)$.
Put $D=1-\sum q_i s_i>0$, $T=\prod(1-q_i)$.
We want the same first-order response to every coordinate increase.
Use the sparse test of \cite{M} at the lower parameters. It takes
value one on the empty set, $(1-q_i)s_i/D$ on singleton $i$,
and zero elsewhere. Its values lie in $[0,1]$ since $D-(1-q_i)s_i\ge1-z$.

Generate the upper sample by adding an independent set $J$ to the lower sample,
including each $i$ independently with probability
$(p_i-q_i)/(1-q_i)$. The expected test value given $J$,
divided by its lower expectation $T/D$, is one for $J=\varnothing$,
$s_i$ for $J=\{i\}$ and zero otherwise. Indeed, if $J=\{i\}$ the test can contribute only when the
lower sample is contained in $\{i\}$, with probability $T/(1-q_i)$. Thus the conditional ratio is at most
$\prod_{i\in J}s_i$. Since $(1-s_i)/(1-q_i)=1/(1-a)$, we obtain
\[
 V\ge\frac TD\left(1-\prod_i
 \left(1-\frac{p_i-q_i}{1-a}\right)\right)
 \ge\frac TD\big[1-(1-\delta/n)^n\big]
\]
by independence and AM--GM. The bracket is $\delta g(\delta/n)$, whereas
\[
 D_n(x,y)=\Delta(1-y/n)^k g(\delta/(n-z)),\qquad
 g(v)=\int_0^1(1-tv)^k\dd t .
\]
We have $n-y=(1-a)(n-z)$, $\delta\le n-z$ and $D=1-az-(1-a)\sum s_i^2\le1-\sum s_i^2$. Hence by monotonicity of $g$ on $[0,1]$,
\[
 \frac{V}{D_n(x,y)}\ge
 \frac{g(\delta/n)}{g(\delta/(n-z))}
 \frac{T}{(1-a)D(1-y/n)^k}
 \ge \frac{\prod(1-s_i)}{(1-\sum s_i^2)(1-z/n)^k}
 \ge R_n(z).
\]
For the last step fix one zero and average the remaining coordinates.
For a pair $v\pm w$ the variable factor is
$((1-v)^2-w^2)/(D_0-2w^2)$ with $D_0\le1-2v^2$.
It increases strictly in $w^2$, since
$2(1-v)^2-D_0\ge(1-2v)^2>0$.

The ratio of $g$ values exceeds one if $z>0$, and $R_n(0)=1>\rho_n$
by the derivative below. For $y\ge1$, thin all successes with a common
probability $t$ maximizing $D_n(tx,ty)$ on $[0,1]$. The derivative
$x(1-tx/n)^k-y(1-ty/n)^k$ is negative when $ty\ge1$, since
$s(1-s/n)^k$ decreases above one. Thus $0<t<1$ and $ty<1$.
Thinning cannot increase $V$, so the same conclusion holds.

\paragraph{The constants.}
The sign of
\[
 \partial_z\log R_n=\frac{2z}{k-z^2}
 -\frac{k}{(k-z)(k+1-z)}
\]
is that of $P=(2z-1)k^2+z(2-3z)k-2z^2(1-z)$.
For $k=1$, $R_2(z)=[(1+z)(1-z/2)]^{-1}$ has minimum $8/9$
at $z=1/2$. For real $k\ge2$, $P''<0$ on $[0,1]$, so
$P'(z)\ge P'(1)=2(k-1)^2$. Also $P(1/2)=(k-1)/4$.
Thus the unique minimizer $z_n$ lies in $(0,1/2]$.
For $k\ge2$ the minimizing root is simple. Differentiate there in $k$,
using $\partial_z R_n=0$ and $\log t>1-1/t$ at
$t=(1-z_n/k)/(1-z_n/(k+1))$, to get
\[
 \frac{\dd}{\dd k}\log \rho_{k+1}>
 \frac{k z_n}{(k+1)(k-z_n)(k+1-z_n)}
 -\frac{z_n^2}{k(k-z_n^2)}
 =\frac{(k-1)z_n^2}{k(k+1)(k-z_n^2)}\ge0.
\]

For a uniform lower bound, Bernoulli's inequality gives
$1-z^2/k\le(1-z^2/k^2)^k$, whence
\[
 R_n(z)\ge\left(1+\frac{z(1-z)}{nk}\right)^{-k}
 \ge \e^{-1/(4n)} .
\]
In particular $\rho_3>8/9$, and
$\rho_n>37/40$ for $n\ge4$, whereas
$c_*\le R_3(16/35)=8037225/8689337<37/40$.

\paragraph{Sharpness and the tribonacci constant.}
Take $t=z_n/k$ and consider
\[
 q=(0,t,\ldots,t),\qquad p=q+\eps\lambda,\qquad
 \lambda=\frac{(1-kt,t(1-t),\ldots,t(1-t))}{1-kt^2}.
\]
The components of $\lambda$ sum to one. Only the empty set loses
mass to first order. Indeed a nonempty set of $a$ successes
avoiding the first coordinate has logarithmic derivative
$(a-1)/(1-kt^2)$ at $\eps=0$, and sets containing the first
coordinate start at zero. The empty set loses mass at rate
$(1-t)^k/(1-kt^2)$. Since $kt<1$, threshold one is optimal
for small $\eps$ and the pooled loss rate is $(1-kt/n)^k$.
Their ratio is precisely $R_n(z_n)$.

The quantity $v=1-kt$ measures how far the lower mean is below one.
It is also the numerator of the perturbation of the zero coordinate.
In this variable the stationarity equation $P=0$ reads
\[
 2v^3+(3k-4)v^2+2(k-1)^2v=k(k-1).
\]
At $k=2$ all three coefficients on the left and the constant on the right equal two. Hence $v^3+v^2+v=1$,
so $v=1/\mathcal T$, $t=\tau$, and $\rho_3=c_*$. In particular
the reciprocal sharp constant has the simple form
\[
                  \frac1{c_*}=\frac{12-2v-4v^2}{9},
\]
by reducing powers modulo $v^3+v^2+v-1$.

\paragraph{The three-coordinate interior threshold.}
It remains to show that the middle threshold in dimension three cannot give a smaller ratio.
Put $r_i=(p_i+q_i)/2$, $S=\sum r_i$, $z_i=1-2r_i$, $z=\sum z_i$,
$\lambda_i=(p_i-q_i)/\Delta$, $u=\Delta/2$. At an optimal second
threshold, $(1-S/3)(1-S)+u^2/9\le0$ by subtracting the two
binomial masses at one and dividing by $\Delta$. Thus $S\ge1$,
and reflection gives $S\le2$, so $|z|\le1$.
The event of at least two successes gives
\[
 \frac{V}{\Delta}\ge
 \frac12\left(1-\sum_{i=1}^3\lambda_i z_jz_k\right)
 -2u^2\lambda_1\lambda_2\lambda_3,\qquad
 \frac{H}{\Delta}=\frac12(1-z^2/9)-2u^2/27,
\]
where $j,k$ are the indices other than $i$.
Projection gives $V/\Delta\ge\max_i\lambda_i$. Thus assume
$\lambda_i<\gamma=H/\Delta$ for all $i$. Set $a_i=1-2\lambda_i$
and $\eta=1-2\gamma$. Then $\sum a_i=1$ and
$0\le z^2/9\le\eta<a_i$. The identity
\[
 \sum_i\lambda_i z_jz_k
   =\frac{z^2}8-\frac12\sum_i a_i(z_i-z/2)^2
\]
settles $z=0$ by AM--GM. Otherwise Cauchy--Schwarz and convexity give
\[
 \sum_i a_i(z_i-z/2)^2\ge\frac{z^2}{4\sum_i 1/a_i},\qquad
 \sum_i 1/a_i\le2/\eta+1/(1-2\eta).
\]
Indeed the maximum on the closed simplex $a_i\ge\eta$ is at a
permutation of $(\eta,\eta,1-2\eta)$. Hence by AM--GM
\[
 \frac VH\ge1-\frac{z^2(1-3\eta)^2}{36(1-\eta)(2-3\eta)}
 \ge\frac{119}{120}.
\]
Use $z^2\le\min(9\eta,1)$. The bound on the loss is largest at
$\eta=1/9$, since $\eta(1-3\eta)^2$ increases up to that point
and $(1-3\eta)^2/((1-\eta)(2-3\eta))$ then decreases.

Some loss really occurs here. Take $q=(1/3,1/3,1/3)$ and
$p=(1/2,1/2,1/2-d)$ with $0<d\le5/54$. The largest singleton mass
under $p$ is $1/8+d/4\le4/27$, and the smallest doubleton mass
is $1/8-d/4>2/27$. Hence the event of at least two successes is
optimal, as it also is after homogenization. Its probabilities give
\[
 V=1/2-d/2-7/27,\qquad H=V+2d^3/27.
\]
At $d=5/54$ this gives $V/H=413343/413468$.

\section{Tests at interior thresholds}
We now assume $k,j\ge1$ and $n\ge4$. We refer to threshold $r$
as rank $r$, reflecting to put the smaller of $k,j$ first when
convenient. The orientation used in \eqref{strip} will be specified
separately.

\subsection{Adding a common bit}

For positive integers $a,b$ put
\[
 \M_{a,b}=b_{a+b,a}(a/(a+b)),\qquad
 E_a=(1+1/a)^a,\quad C_a=1-\frac{1}{2(a+1)} .
\]
We have $\M_{a+1,b}/\M_{a,b}=E_a/E_{a+b}$, $E_a\uparrow\e$
and $C_a\ge E_a/\e$. Indeed
\[
 F(a):=\log(\e/E_a)=\int_0^1\frac{u}{a+u}\dd u
 \ge\int_{1/2}^1\frac{1}{a+u}\dd u=-\log C_a ,
\]
by moving the weight to the right. We write $M=\M_{k,j}$ and $\psi_a(s)=\e^{-s}s^a/a!$.

Assume \eqref{strip}. If $\Delta\ge1$, adjoin a common
independent Bernoulli of mean $t=k+1-y$. The lower mean is now
$k+1$ and the upper mean at least $k+2$. Hoeffding at threshold
$k+2$ gives
\[
 V\ge\int_y^x b_{n,k+1}((s+t)/(n+1))\dd s .
\]
The ratio of this integrand to $\chi(s)$ is increasing, with
logarithmic derivative
\[
 \frac{s-kt}{s(s+t)}+
 \frac{j(1-t)}{(n-s)(n+1-s-t)}\ge0 .
\]
At $s=y$ the numerator equals $\M_{k+1,j+1}$, while
$\chi(y)\le\M_{k,j}$. Hence $V/H\ge E_kE_j/(E_m E_n)$.

\subsection{Random deletion}

For any $\Delta>0$ put $w_i=(p_i-q_i)/\Delta$ and
$p_i(t)=q_i+t\Delta w_i$. Delete a random index $i$ with probabilities
$w_i$, independently of the observations, writing $Y_t$ for the
remaining count under $P_{p(t)}$. For each integer $\ell$, the
full count $N$ satisfies
\begin{equation}\label{deriv}
 \Prob_p\{N>\ell\}-\Prob_q\{N>\ell\}
 =\Delta\int_0^1\Prob\{Y_t=\ell\}\dd t
\end{equation}
by differentiation. The identity persists on adding the same
independent bit to $N$ and $Y_t$.

For each $t$, $Y_t$ is itself Poisson--binomial of degree $m$.
Indeed its generating polynomial is
$\prod_i L_i(z)\sum_i w_i/L_i(z)$ with
$L_i(z)=1-p_i(t)+p_i(t)z$. For distinct interior parameters and
positive weights the decreasing rational sum has one zero between
successive negative poles. The other cases follow by approximation
and compactness. This is the random-deletion argument of
\cite[proof of Lemma 2.2]{L}.

In particular $V/\Delta$ dominates the average response
$\int_0^1\E\pi_{Y_t}\dd t$ of any probability vector $\pi$ on
$\{0,\ldots,m\}$, by mixing the corresponding thresholds. Write
\[
 r_i=(p_i+q_i)/2,\quad S=(x+y)/2,\quad
 \alpha=\sum_i w_i r_i,\quad U=S-\alpha .
\]
The mean of $Y_t$ runs affinely over $[\ell,h]$ with
\[
 \ell=y-\sum_iw_iq_i,\quad h=x-\sum_iw_ip_i,\quad
 (\ell+h)/2=U,\quad \lambda=h-\ell=\Delta(1-\sum_iw_i^2)
 \le m\Delta/n.
\]
Projection on coordinate $i$ gives $w_i\le V/\Delta$. If $\lambda=0$,
one $w_i$ equals one and $V\ge\Delta\ge H$. Henceforth $\lambda>0$.

\paragraph{Fixed-mean reduction.}
For a given mean, the largest and smallest expectations of
an arbitrary function of a Bernoulli sum are attained by a
shifted binomial, possibly padded with zero parameters.

This is the fixed-mean reduction of Hoeffding \cite{Hoeffding}. Among minimizers, choose one with the fewest interior parameters.
For a pair of interior parameters with fixed sum, the expectation is
a constant plus a multiple of their product, by symmetry and
multiaffinity. At unequal interior parameters a minimum would require
this multiple to vanish, allowing one coordinate to be pushed to
the boundary. So all interior parameters are equal. The same proof applies to a maximum.
We will repeatedly compare two such laws of different degrees by
padding the shorter one with zeros and using Hoeffding.

\begin{lemma}[Two adjacent atoms]\label{adj}
Let $Z$ be a sum of $k+j$ independent Bernoulli variables with mean
$k+s$, where $k,j\ge1$ and $0\le s\le1$. Put
$Z_v\sim\Bin(k+v,(k+s)/(k+v))$. If $0\le t\le1/2$ and
$F(Z)=(1-t)\Prob(Z=k)+t\Prob(Z=k+1)$, then
\[
                    F(Z)\ge\min\{F(Z_1),F(Z_j)\}.
\]
Both candidates are feasible, by padding with zeros.
For $1/2\le t\le1$ and $j\ge2$, reflection gives the same
conclusion with $Z_1$ replaced by $k+\Bin(j,s/j)$ in distribution.
\end{lemma}
\begin{proof}
Take $0<s<1$ by continuity. The fixed-mean reduction gives a
minimizer of the form $k-u+\Bin(u+v,(u+s)/(u+v))$, with
$0\le u\le k$, $1\le v\le j$. At fixed $v$ the mass at $k$ equals
\[
 A_{u,v}=\M_{u,v}(1+s/u)^u(1-s/v)^v
\]
with the limiting convention for $u=0$. This decreases in $u$ since
\[
 \log\frac{A_{u+1,v}}{A_{u,v}}=
 \int_0^s\frac{z\dd z}{(u+z)(u+1+z)}
 -\int_0^1\frac{vz\dd z}{(u+z)(u+v+z)}\le0.
\]
The sum of the two masses is minimized at $u=k$ by Hoeffding,
applied in degree $k+v$. The test is $(1-2t)$ times the first
mass plus $t$ times their sum. Thus it suffices to take $u=k$.

Put $L_v=(v-s)/A_{k,v}$. Then
\[
       F(Z_v)=\frac{(1-t)(v-s)+tv(k+s)/(k+1)}{L_v}.
\]
Since the numerator is affine, it suffices to prove discrete
convexity of $L_v$. Up to a constant independent of $v$,
\[
 L_v=\frac{(v+1)^v}{(v-s)^{v-1}}\prod_{i=1}^{k-1} E_{v+i},
 \qquad E_x=(1+1/x)^x .
\]
First take $k=1$ and extend the formula to real $v>1$. For $v\ge2$ we prove convexity. Write
\[
 X=\partial_v\log L_v=\frac{1-s}{v-s}
   +\log\frac{v+1}{v-s}-\frac1{v+1}.
\]
The derivative of $L_v''/L_v=X^2+\partial_v X$ with respect to
$s$ is $2(1-s)(X-1/(v-s))/(v-s)^2$. The bracket decreases in $s$
with derivative $-s/(v-s)^2$, so it suffices to check the endpoints.
At $s=0$, use $X=1/v+I$ with $I=\int_0^1 z/(v+z)^2\dd z$ and $\partial_v I\ge-2I/v$.
At $s=1$ use
\[
 X\ge 2/v+2/(3v^3)-1/(v+1)
 \ge\sqrt{2/(v^2-1)-1/(v+1)^2}=\sqrt{-\partial_v X}.
\]
For the second inequality, squaring and clearing denominators gives
$3w^5+27w^4+94w^3+151w^2+99w+9\ge0$ for $w=v-2$.
At the remaining integer step,
\[
 L_1+L_3-2L_2=2+64/(3-s)^2-18/(2-s)
     =\frac{2(1-s)(1+s)^2}{(2-s)(3-s)^2}\ge0
\]
in the displayed normalization.

Finally $L_v/v$ increases, since $X\ge X|_{s=0}\ge 1/v$ and
the $E$ factors increase. Multiplication by any $B_v=E_{v+i}$,
$i\ge1$, preserves discrete convexity here. Indeed
$E'_x=E_x\int_0^1 z/(x+z)^2\dd z$ gives
\[
 \frac{B_{v+1}-B_v}{B_v-B_{v-1}}\ge
 \left(\frac{v}{v+1}\right)^2\ge
 \frac{v-1}{v+1}\ge\frac{L_{v-1}}{L_{v+1}} .
\]
Multiply out and use $L_{v-1}+L_{v+1}\ge2L_v$ to finish.
\end{proof}

\section{The central ranks}
Reflect to arrange $2\le k\le j$. We first prove the bound for
$k\ge4$. The short-gap argument will also dispose of much of
$k=2,3$. When $\Delta\ge1$ the comparison after adding a common
bit works in either orientation, so we will state explicitly
which of the two indices occurs first.

\subsection{Rank five and higher}

Assume $j\ge k\ge4$.
For $\Delta\ge1$ the common-bit bound above suffices. Indeed
\[
 \frac{E_kE_j}{E_mE_n}\ge (E_k/\e)\exp(-1/(8k^2))>8/9
\]
since $1/(j+u)-2/(m+1/2+u)\le1/(4k^2)$.

\paragraph{Short gaps, $\Delta\le1$.} We use a half-unit extension of Hoeffding's central atom comparison.
If a Poisson--binomial of degree $a+b$, $a,b\ge1$, has mean $a+z$ with
$|z|\le 1/2$, its atom at $a$ is at least the matching binomial
atom. By fixed-mean reduction, it suffices to show that
$R_{a,b}(z)=b_{a+b,a}((a+z)/(a+b))$ decreases when $a$ or $b$
is increased by one at fixed $z$ with the other index positive.
If an initial index is zero, increase it first (two zeros give
the trivial deterministic case). By symmetry only increasing $a$
with $b\ge1$ matters. The ratio is
\[
 \frac{R_{a+1,b}(z)}{R_{a,b}(z)}
 =\frac{(1+z/(a+1))(1+1/(a+z))^a}{E_{a+b}} .
\]
For $a=0$ this is at most $3/4$, with $z=0$ interpreted by continuity. Otherwise the log numerator has
derivative $z/((a+z)(a+1+z))$ and is largest at $-1/2$.
For $a=1$ that numerator equals $E_2$. For $a\ge2$ its log
excess over $\log E_a$ is at most $1/(8(a^2-1/4))$, whereas
\[
 \log(E_{a+1}/E_a)=\int_0^1 \frac{u\dd u}{(a+u)(a+1+u)}
 \ge\frac{1}{2(a+1)(a+2)}\ge\frac1{8(a^2-1/4)}.
\]
This proves the comparison. Its radius $1/2$ is sharp. For mean
$1+s$ the atom at one of two equal trials padded by zero falls
below the matching three-trial atom as soon as $1/2<s<1$.

Let $S=(x+y)/2$, $U=(\ell+h)/2$, and
$\lambda=h-\ell\le m\Delta/n$. Activity implies $S\ge k$ since
$b_{n,k}((k+z)/n)\ge b_{n,k}((k-z)/n)$ for $0\le z\le k$ by the series for $\operatorname{arctanh}$
and monotonicity on the left of the mode. Also,
putting $a=k+1$, if $S\ge a$ then
\[
 1\le\frac{a}{\Delta}\log(x/y)
 \le \frac a S\left(1+\frac{\Delta^2}{12(S^2-\Delta^2/4)}\right),
 \qquad S-a\le\frac{\Delta^2}{11a}.
\]
Here the first inequality follows from activity at $a$ and
$\log((n-y)/(n-x))\ge\Delta/(n-S)$, and the second from the
series for $\operatorname{arctanh}$.

Now $S-1\le U\le S$. Also $\alpha\ge(\Delta/2)\sum w_i^2\ge\Delta/(2n)$. If $U>a$ first thin all observations with
retention probability $\rho=a/U$, otherwise take $\rho=1$.
The deletion means now have midpoint $\rho U\in[k-1,k+1]$ and
width $\rho\lambda$. Set $A=k$ if $U\le k$ and $A=k+1$ otherwise. Add a common
bit of mean $A-\rho U$ and put $B=n-A$. The half-unit comparison, the
deletion identity and the arithmetic-geometric mean bound
\[
 \frac{R_{A,B}(z)+R_{A,B}(-z)}{2\mathcal M_{A,B}}
 \ge (1-z^2/A^2)^{A/2}(1-z^2/B^2)^{B/2}
 \ge1-\frac{z^2}2(1/A+1/B)
\]
give
\[
 V/\Delta\ge \rho\,\mathcal M_{A,B}
 \bigl(1-(1/A+1/B)\lambda^2/24\bigr).
\]
If $A=k$, then $\rho=1$ and this is at least
$M(E_2/E_4)(1-5/144)>8M/9$ even for $k\ge2$, since
$F(j)-F(m)\le F(j)-F(2j)\le F(2)-F(4)$.

For $A=k+1$ put $D=1/(k+1)+1/j$. We claim
$\gamma/M\le1-D\lambda^2/24$. Indeed $\gamma/M$ averages
$f(z)=(1+z/k)^k(1-z/j)^j$ on an interval of length $m\Delta/n$.
For $0\le z\le1/2$ we have $f(-z)\le f(z)$ and by Jensen
\[
 -\log f(z)=\int_0^z u\left(\frac1{k+u}+\frac1{j-u}\right)\dd u
 \ge \frac{z^2}2 D',\qquad D'=1/(k+1/3)+1/j.
\]
Since $D'-D\ge (D')^2/16$ for $j\ge k\ge2$,
$f(\pm z)\le 1-Dz^2/2$. Outside $[-1/2,1/2]$ keep the
endpoint bound by unimodality. The average of this majorant is
largest on the centered interval, proving the claim. Consequently
\[
 V/H\ge\rho E_k/E_m\quad(k\ge2),\qquad
 \rho E_k/E_m\ge (1-1/275)E_4/\e>8/9\quad(k\ge4).
\]

\paragraph{A comparison for the next two ranks.}
For $k=2,3$ and $j\ge k$ with $\Delta\ge1$,
suppose \eqref{strip} holds and write $y=k+h$. At gap one the
common bit gives numerator $A$ and denominator $H_h$ where
\[
 A=\int_0^1 b_{n,k+1}((k+1+t)/(n+1))\dd t,\qquad
 H_h=\int_0^1\chi(k+h+t)\dd t .
\]
By the common-bit calculation the ratio of the integrands increases with $t$, so $A/H_h$
is a lower bound for $V/H$ at every gap at least one.
Also $H_h$ decreases with $h\ge0$ on its domain, by log concavity
and $\chi(k)/M=E_j/E_m\ge E_k/E_m=\chi(k+1)/M$.

For $n\ge9$ we can bound this ratio by its Poisson limit. Put
$K_r(t,N)=b_{N-1,r}((r+t)/N)/\psi_r(r+t)$. Then
$(\log K_r)'=(1-t)/(N-r-t)$, so $K_k(h+t,n)\le K_k(1,n)$ and
\[
 K_{k+1}(t,n+1)\ge K_{k+1}(0,n+1)
 \left(1+\frac{t-t^2/2}{n-k}\right),\qquad 0\le t\le1.
\]
Since $K_{k+1}(0,n+1)/K_k(1,n)=E_{n-k-1}/E_n$ and
$\psi_{k+1}(k+2)/\psi_{k+1}(k+1)>.872$, integration gives
\begin{equation}\label{poisson}
 \frac A{H_h}\ge
 \underbrace{\left(1-\frac{k+1}{2n(n-k-1)}\right)
 \left(1+\frac{.872}{3(n-k)}\right)}_{>1}
 \frac{\int_0^1\psi_{k+1}(k+1+t)\dd t}
      {\int_0^1\psi_k(k+h+t)\dd t}.
\end{equation}
Here we used the integral formula for $F$ to bound the ratio of the
$E$'s. After subtraction of one the prefactor has a numerator
with positive coefficients in $n-9$ for both $k=2,3$.
The integrals can be evaluated by
$-\frac{\dd}{\dd u}\sum_{i=0}^r\psi_i(u)=\psi_r(u)$.

\subsection{Rank four}
Let $k=3$, $j\ge3$. The same analytic argument works with a few
refinements. We use
\[
 E_3/\e>.872,\quad E_3/E_{25}>8/9,\quad E_3/E_{25}<.89,
 \qquad E_j/E_m\ge1-3/(2jm)
\]
by the integral formula for $F$. Also $M\ge 3^3/(6\e^3)>.224$.

\paragraph{An exact atom envelope.}
For a Poisson--binomial of degree $k+j$ and mean $k+s$ with
$0\le s\le1$, its atom at $k$ is at least
\[
 \min\left\{R_{k,j}(s),
       (1-s)\left(1-\frac{1-s}{k+1}\right)^k\right\}.
\]
This is Lemma~\ref{adj} with $t=0$.

\paragraph{Short gaps.}
Suppose $\Delta\le1$ and $U>3$ (the case $U\le3$ was covered
above). For $U\le4$, $m\le25$ the previous centered bound suffices.
If $m\ge26$, $U=3+\delta$ with $0<\delta\le.4$, use the
atom envelope directly. For $-.5\le z\le.9$ we have
\[
 \frac{\Prob(Y_t=3)}M\ge 1-.235 z^2-4(z-.74)_+,
 \qquad z=\E Y_t-3 .
\]
Indeed $R_{3,j}(z)/M\ge1-(1/2.5+1/(j-.9))z^2/2$ by integration.
For $z\le0$ use the half-unit comparison. For $z\ge0$ the second
candidate $q=(1-z)(1-(1-z)/4)^3$ satisfies
$q/M\ge q/.24$ since $M\le\mathcal M_{3,23}<.24$.
On $[0,.74]$, $q/.24-1+.235z^2$ is decreasing with positive
endpoint value since $q'=-z(1-(1-z)/4)^2$. Beyond $.74$ its derivative
is at least $-1/.24+.47\cdot.74>-4$. Averaging yields
\[
 V/(M\Delta)\ge1-.235(.4^2+1/12)-2(.16)^2>8/9
\]
since the average of the convex positive part is largest at
$\delta=.4$, $\lambda=1$.

For $U\ge3.4$ and $m\ge26$ use the centered bit at $4$.
Set $w=m\Delta/n\ge\lambda$. Now $f(z)\le1-z^2/8$ on
$[-1,1]$ by the previous Jensen argument with
$D'=1/(3+2/3)$. Cap this bound at $|z|=1$ outside that interval.
The midpoint $mS/n-3$ of the target interval is at least
$r=.4-3.4/n$. Thus $\gamma/M\le1-(r^2+w^2/12)/8$.
If $U\le4$, the asserted inequality follows from
\[
 .872\left(1+\frac1{2n}\right)
 \left(1-\frac{w^2}{24}(1/4+1/j)\right)
 >\frac89\left(1-\frac{r^2+w^2/12}{8}\right).
\]
Indeed $\e/E_m\ge1+1/(2n)$, and the displayed inequality follows
by expansion at $w=0,1$ using $j=n-4$, $n\ge27$.
If $U>4$, then $S-U\ge\Delta/(2n)$ and $S-4\le\Delta^2/44$
force $n\ge22$. For this case (including $m\le25$) take $r=1/2$
and replace the left side above by the smaller bound
$.872(1-1/176)(1-(1/4+1/18)w^2/24)$, still sufficient
at $w=0,1$.

\paragraph{Long gaps.}
Let $\Delta\ge1$. Use the strip and add the bit of mean
$1-h$ if the lower mean on the chosen side is $K+h$, $0<h<1$,
where $(K,J)$ is $(3,j)$ or $(j,3)$ after reflection.
For this comparison it suffices to take $\Delta=1$ since the
integrand ratio increases. In the reflected case $(K,J)=(j,3)$
the numerator per unit gap is at least
\[
 M\frac{E_j}{E_m}\int_0^1
 (1+z/(j+1))^{j+1}(1-z/3)^3\dd t,
 \qquad z=\frac{nt-j-1}{n+1}.
\]
The integrand is at least $1-(1/j+(n+1)/(3n))z^2/2$ by
integration. Hence the ratio is at least
\[
 \left(1-\frac{3}{2jm}\right)
 \left(1-\left(\frac1j+\frac{n+1}{3n}\right)
 \frac{(j+1)^3+27}{6n(n+1)^2}\right)>8/9.
\]
After clearing denominators the difference has positive
coefficients in $j-3$.

Suppose $(K,J)=(3,j)$. Use the notation of \eqref{poisson}.
At $h=0$ the integrand ratio starts at $E_3/E_n$ and increases.
As $H_h\le H_0$, this settles $n\le25$. Take $n\ge26$.
For $h\ge.1$ use monotonicity of $H_h$ and the Poisson ratio at $.1$, which exceeds $.894$.
We will also use $\chi(3)=\mathcal M_{3,n-3}>.224$ and
$\chi(3+t)\ge\chi(3)(1-.2t^2)$ for $0\le t\le1.1$.
Indeed $(\log\chi)'(3)>0$ and
$(\log\chi)''(3+t)\ge-1/3-j/(j-.1)^2>-.4$.

Finally let $0<h<.1$ and return to the actual gap $\Delta\ge1$.
Hoeffding applies to the upper-law tail at four. The lower-law tail
exceeds the homogeneous one by at most $.0224$. Indeed an extremal
candidate has tail at $a+1$ in $\Bin(a+b,(a+h)/(a+b))$ with
$0\le a\le3$, $b\ge1$. For $a\ge2,b\ge2$ its derivative is
at most $\mathcal M_{2,1}=4/9$. At $h=0$ it is no larger than
the homogeneous tail by Hoeffding, and the latter has derivative
$\chi(3+h)\ge.224(1-.002)>.222$. For $b=1$ the candidate is
at most $(3.1/4)^4<.361$. For $a=0$ use Markov, and for
$a=1,b\ge2$ its value at zero is at most $1-2/\e$ (add zeros
and apply Hoeffding), with derivative at most $1/2$.
In these remaining cases compare with the homogeneous tail
at $h=0$, at least $11/32$ by padding six trials of mean $1/2$.
As $H\ge H_{.1}\ge.224\int_0^1(1-.2(t+.1)^2)\dd t>.204$,
the claimed bound follows.

\subsection{Rank three, long gaps}
Let $k=2$, $j\ge2$ and $\Delta\ge1$. Use the strip and notation of the preceding subsection. In the reflected case $K=j\ge3$, $J=2$
the same argument gives
\[
 \left(1-\frac1{jm}\right)
 \left(1-\left(\frac1j+\frac{n+1}{2n}\right)
 \frac{(j+1)^3+8}{6n(n+1)^2}\right)>8/9
\]
by clearing denominators and expanding in $j-3$.

Suppose $K=2$ (including $j=2$) and write $h=y-2$.
Use the same $A,H_h$ as in \eqref{poisson}. For $5\le n\le8$,
substitution gives $A/H_0>.893$. Take $n\ge9$.
The Poisson ratio in \eqref{poisson} exceeds $.8825$
at $h=.21$ and $.8915$ at $h=.25$. This proves the claim
for $h\ge.25$.

For $.21\le h\le.25$ improve the common-bit bound by $.0027$.
The lower augmented law has mean $3$ with one fixed bit of
parameter $p=1-h$. Its tail at four is below the matching
binomial tail by at least $.0027$. To see this, fix the bit
and maximize the tail on the remaining trials. Fixed-mean
reduction leaves $2-u$ certain successes and $u+b$ equal
trials of parameter $r=(u+1-p)/(u+b)$, $0\le u\le2$, $b\ge1$.
For $b\le4$, there are at most seven trials including the bit,
and Hoeffding gives the claim since the matching tail in degree
nine exceeds that in degree seven by more than $.0027$.

For $b\ge5$ vary the fixed parameter $p$ while holding the total
mean fixed. If $L(p)$ is the resulting tail, differentiation gives
\[
 -L'(p)=(p-r)\frac{(u+b)p}{(u+1)(b-1+p)}
 b_{u+b-1,u}(r).
\]
On $1/2\le p\le.74$, $r\le3/8$ and the binomial mean is
$u+1-p-r$, within half a unit of $u$. Thus its atom at $u$ is
at least $1/4$ by the half-unit argument, increasing the two
indices to $2$ and infinity and using
$\min_{|z|\le.5}\psi_2(2+z)>1/4$.
The derivative $L^{\prime}(p)$ remains nonpositive up to the actual $p$. Apply
Hoeffding at $p=1/2$ and integrate to get the required deficit
since $\int_{.5}^{.74}(p-3/8)p\dd p/12>.003$.
At gap one this proves the desired comparison since
$.8825H_h+.0027>8H_h/9$ by $H_h\le M\le.375$.
For larger gaps the integrand ratio is increasing, and at
$t=1$ it is already above $8/9$ since
$K_3(1,n+1)\ge K_2(1,n)$ by the preceding estimates and
$\psi_3(4)/\psi_2(3.21)>.93$.

Finally suppose $0<h<.21$. Here $K_2(t,n)\ge1$ on $[0,1.21]$.
Indeed $\log K_2(0,n)\ge2/n-1/(n-1)>0$ by
$\log(1-x)\ge-x-x^2/(2(1-x))$ and $\log(K_2(1.21,n)/K_2(0,n))\ge 1/(2(n-2))-.21^2/(2(n-3.21))>0$.
Thus $H\ge H_{.21}>.24$ by the Poisson integral and
$\chi(2+h)\ge \psi_2(2.21)>.267$.
Hoeffding applies at the upper endpoint. The lower homogeneous
tail at three is at least $.320+.267h$ by padding seven trials
and integrating. The lower-law tail exceeds this homogeneous
tail by at most $.025$. Indeed the fixed-mean candidate is the
tail at $a+1$ in $\Bin(a+b,(a+h)/(a+b))$, $0\le a\le2$,
$b\ge1$. At $a=2,b\ge3$ its derivative is at most
$\mathcal M_{2,2}=.375$ and at $h=0$ Hoeffding applies.
For $a=2,b=1,2$ the derivatives are at least $.375$ and
the values at $h=.21$ are below $.4$. For $a=1,b\ge2$ the
tail is at most $1-2/\e+h/2$ by padding at zero and bounding
the derivative. For $a=1,b=1$ it equals $(1+h)^2/4$, and for
$a=0$ use Markov. Since $.025<.24/9$, this proves the claim.

\subsection{Rank three, short gaps}

\begin{lemma}
Let $j\ge5$, $m=j+2$ and $P(u)=b_{m,2}(u/m)$.
For a Poisson--binomial $Y$ of degree $m$ and mean
$3/2\le u\le19/6$,
\[
 6\Prob(Y=2)+3\Prob(Y=3)\ge8P(u)-uP'(u).
\]
\end{lemma}
\begin{proof}
The right side is the matching binomial expression. Take nonintegral
$u$ by continuity. By fixed-mean reduction a minimizer consists
of $a$ certain successes and $b$ fractional trials, each of mean
$t/b$, $t=u-a$, with the rest zero. Averaging an unequal pair decreases $2\Prob(Y=2)+\Prob(Y=3)$
if $2R_0+R_3<3R_1$, where $R_i$ are the count probabilities
on the remaining coordinates. This follows by expansion in the
two parameters at fixed sum.

Suppose $a=0$, $6\le b<m$, and pair a fractional parameter
with zero. Or suppose $a=1$, $u>2$, and pair a fractional
parameter with the certain success. In either case
\[
 \frac{2R_0+R_3}{R_1}
 =\frac{2(b-t)}{(b-1)t}+\frac{(b-2)(b-3)t^2}{6(b-t)^2}<3 .
\]
Indeed this is convex in $t$. Check $t=3/2,19/6$ at $b\ge6$
in the first case and $t=1,13/6$ at $b\ge4$ in the second by
clearing denominators and expanding in $b-6,b-4$ respectively.
For $b=2,3$ in the second case the last term vanishes and the first is below two.

For $a=0$ and $2\le b\le5$ simply increase $b$ by one.
Directly,
\[
 D_b(u)=2b_{b,2}(u/b)+b_{b,3}(u/b)
 > D_{b+1}(u).
\]
Here $b_{2,3}=0$. Substitute $u=(9+19x)/(6+6x)$ to get
positive coefficients after clearing denominators in each case.
At the other extreme, $a=3$ gives response at least
$4-u\ge5/6$ by Markov, larger than $D_5(u)\le.8064$
for $3\le u\le19/6$.

If $a=2$, pair a certain success and a fractional parameter.
If $a=1$, $u<2$ and $b<m-1$, pair a zero and a fractional
parameter. In both cases $R_0=0$ and the other coordinates
include a certain success, with $t\le7/6$. Thus
$R_3/R_1=\binom{b-1}2(t/(b-t))^2<3$.
Only $a=1$, $u<2$, $b=m-1$ remains. Here the ratio to the
matching binomial response equals, with $z=u-2$,
\[
 \frac{3E_{j+1}(1+z)((5+z)j-4z)}
        {(2+z)^2((8+z)j-6z)}\ge1.
\]
Use $E_{j+1}\ge5/2$, clear denominators, and substitute
$z=-1/(2+x)$, $j=5+w$ to obtain nonnegative coefficients.
\end{proof}

Return to $k=2$, $\Delta\le1$. If $U\le2$ the centered bit
already suffices. For $U\le3$, $n\le7$ the same holds since
$E_2/E_6>8/9$. If $U>3$, then $\Delta/(2n)\le S-U<\Delta^2/33$,
so $n\ge17$. Thus take $n\ge8$ and $U=2+\delta$, $\delta>0$.
Write $b=m/n$, $w=b\Delta\ge\lambda$.

If $\delta\le.05$, the single atom at two suffices.
For $-.5\le z\le.55$ the atom envelope and half-unit bound give
$\Prob(Y_t=2)\ge M(1-.45z^2)$ for $z=\E Y_t-2$.
Indeed $1/1.5+1/(5-.55)<.9$ and the other candidate at
$.55$ exceeds $\mathcal M_{2,5}$. Average to obtain
$V/(M\Delta)\ge1-.45(.05^2+1/12)>8/9$.

Suppose $.05\le\delta\le2/3$. Write an overline for the average
over the deletion interval of midpoint $U$, width $\lambda$.
The function $P$ is concave on $[5/4,19/6]$ since
$(m-1)(u-2)^2\le2j$ there. Its average on every interval centered
at $U$ of width at most one decreases as the midpoint moves right.
Indeed for $0<s\le1/2$,
\[
 \frac{P(U+s)}{P(U-s)}
 \le\left(\frac{2.05+s}{2.05-s}\right)^2\e^{-2s}\le1
\]
by monotonicity of $\operatorname{arctanh}(t)/t$ and
$2\log(51/31)<1$, and use log concavity for larger midpoints.
In particular $\overline{P'}\le0$.

Set $c=\max(0,U-bS)\le U/n$. The target $\gamma$ averages
$P$ over width $w$ at $bS$. Moving its midpoint left to $U-c$
if necessary and then decreasing the width to $\lambda$ gives
\[
 \gamma\le\overline{P(u-c)}\le\overline P-c\overline{P'}.
\]
The translation uses global log concavity. After translation the intervals used for width reduction and the tangent bound lie in
$[5/4,19/6]$ since $U-c\ge bU$. The preceding lemma and
the strict opposite monotonicity of $u,P'$ now give
\[
 9V/\Delta\ge 8\overline P-\overline{uP'}
 >8\overline P-U\overline{P'}
 \ge8\overline P-8c\overline{P'}\ge8\gamma.
\]

Finally if $\delta\ge2/3$, apply the centered bit at three.
For $U\le3$ take $(d,D_0,\rho_0)=(2/3,.315,1)$.
For $U>3$ take $(d,D_0,\rho_0)=(4/5,.295,98/99)$, so
$\rho_0\le\rho$. Put $r=d-(2+d)/n$ and
$D=D_0+1/(2j)$. On $|z|\le d+1/2$,
$f(z)\le1-Dz^2/2$ by the Jensen argument above since
\[
 D'=(2+2(d+1/2)/3)^{-1}+1/j,\qquad
 D'-\tfrac14(d+1/2)^2(D')^2\ge D.
\]
The target midpoint $bS-2$ is at least $r$. Capping the
majorant outside this interval and comparing with the average
centered at $r$, we find $\gamma/M\le1-D(r^2+w^2/12)/2$.
Thus the centered estimate suffices by
\[
 .8277\left(1+\frac1{2n}\right)\rho_0
 \left(1-\frac{w^2}{24}(1/3+1/j)\right)
 >\frac89\left(1-\frac D2(r^2+w^2/12)\right).
\]
Here $E_2/\e>.8277$. At $w=0,1$ clear denominators and
expand in $n-8$ or $n-17$, respectively by case. All
coefficients are positive.

\section{The second threshold}\label{second}
We may reflect to assume $k=1$, $j=n-2$ and $n\ge4$, regardless
of the orientation in \eqref{strip}.

\subsection{A midpoint test}
First bound the separation per unit gap of an arbitrary
ordered pair with midpoint sum $S\le1$. Put $b=\min r_i$ and test
\[
 f(X)=\prod_i\left(1-\frac{X_i}{1+r_i-b}\right).
\]
In $\E_q f-\E_p f$ the even terms of the midpoint expansion cancel
and all odd terms are nonnegative. Keeping just the linear terms
and omitting one unit factor in AM--GM gives
\[
 \frac V\Delta\ge\frac{(1-b)^{n-1}}{\prod(1+r_i-b)}
 \ge\left(\frac{1-b}{1+(S-nb)/(n-1)}\right)^{n-1}
 \ge(1+S/(n-1))^{1-n},
\]
since the middle base is nondecreasing in $b$. We may apply this
test after retaining each success independently with a prescribed
probability. The midpoint sum and gap then refer to the retained
observations, whose distance is at most $V$.

\subsection{Lower mean at most one}

\begin{proposition}
Suppose $n\ge4$ and threshold two is optimal. If
$y\le1$ and $x\le5/3$, then $V>(8/9)H$.
\end{proposition}
\begin{proof}
Put $m=n-1$, $b=m/n$ and
\[
 P(z)=b_{m,1}(z/m),\qquad
 P_t(z)=(1-t)P(z)+t b_{m,2}(z/m),\qquad
 Q_t(z)=(1-t)z(1-z/2)+tz^2/4.
\]
For $0\le t\le1/2$ the two-atom test at deletion mean $z\in[0,2]$
gives at least $\min(P_t(z),Q_t(z))$. For $z\ge1$ this is Lemma~\ref{adj}. For $0<z<1$ it suffices to consider $\Bin(v,z/v)$.
Their response
\[
 z(1-z/v)^{v-1}\left(1-t+t\frac{(v-1)z}{2(v-z)}\right)
\]
decreases with $v$. Indeed for $v\ge2$ the negative log derivative
of the first factor is
$\int_0^z(1-u)/(v-u)^2\dd u\ge z(1-z)/(v(v-z))$,
and the log derivative of the bracket is at most
$z(1-z)/(2(v-z)^2)$. The step from one to two is immediate. Use continuity at zero.

For clarity, the ranges where we use just $P_t$ are
\[
 \begin{array}{c|ccc}
 t&0&0&1/8\\
 m\ge &3&5&5\\
 z\le &3/2&23/15&5/3 .
 \end{array}
\]
Indeed $(Q_t-P_t)/z$ is concave and vanishes at zero, by
differentiating. At the right endpoint it suffices to check the
least degree displayed. For the first column there is equality at
$m=3$ and strict inequality at $m=4$. Each strict comparison
persists in all higher degrees by applying Lemma~\ref{adj}
with the smaller binomial padded by zeros. Also $P_t$ is concave on
$[0,2]$, since $2P_t=(2-t)P-tzP'$ and $P''\le0\le P'''$ there.

Assume failure. Then $V/\Delta\le (8/9)\max P\le32/81<2/5$,
so $w_i=(p_i-q_i)/\Delta<2/5$. Write $S=(x+y)/2$,
$r_i=(p_i+q_i)/2$ and $\alpha=\sum w_i r_i$.
We have $\alpha>2/(3n)$. Indeed retaining success $i$ with
probability $(1-nr_i/2)_+$ gives a midpoint sum at most $1/2$
and gap fraction at least $1-n\alpha/2$. The midpoint test
would otherwise give $V/\Delta\ge(2/3)\e^{-1/2}>2/5$.

Take $s$ uniform on $[y,x]$, and write $z=bs$. Then
$\gamma=\E P(z)$. Under weighting by $P(z)$, denoted by $\E_*$,
\[
 \E_*[1/z]\le 1/b,\qquad \E_*z\ge b,
\]
since the ratio of the first kernel to the second is $1/z-1/m$ and threshold two is optimal. Then use Jensen. Also $y\ge1/3$.
Indeed $x(1-x/n)^m\le y(1-y/n)^m$ implies $S\ge1$ since for
$0<v<1$ we have
$\log((1+v)/(1-v))\ge m\log((1+v/m)/(1-v/m))$.

The actual deletion interval starts at $\ell\ge3y/5$ and has
slope $1-\sum w_i^2\in[3/5,b]$ as a function of $s$. Its center
is $bS+c$ with $c=S/n-\alpha\le2/(3n)$.
Put $D=b-3/5$. First suppose $c\ge-Dy$. Enlarge its slope
to $b$ about the same center. By concavity, it suffices to
prove $\E P_t(z+c)>(8/9)\gamma$, with $t$ valid on this
enlarged interval.

If $c=-d\le0$ and $bx-d\le3/2$, use $t=0$. The two
factors in
\[
 \frac{P(z-d)}{P(z)}=(1-d/z)(1+d/(m-z))^{m-1}
\]
are nonnegative and increasing. Chebyshev's inequality and Jensen
give a weighted average at least
\[
 \frac{P(b-d)}{P(b)}\ge\frac{P(3/5)}{P(b)}
 =\frac{3(m+1)}{5m}\left(1+\frac{2m-3}{5m^2}\right)^{m-1}
 >\frac89 .
\]
For the last step truncate the binomial expansion through the
cubic term. After subtracting $8/9$ and clearing denominators
all coefficients in $m-3$ are positive.

If $c=-d\le0$ and $bx-d>3/2$, then $m\ge10$ and $a=d/b<1/6-3/(2m)$.
Use $t=1/8$. The additional factor in the ratio is
$7/8+R(z-d)/8$ with $R(u)=(m-1)u/(2(m-u))$, increasing and convex.
Hence the weighted average is at least
\[
 (1-a)(1+a/m)^{m-1}\left(7/8+R(b-d)/8\right)
 \ge\frac{35}{36}\cdot\frac{11}{12}>\frac89 ,
\]
since $a+1/m<1/6$ and $R(b-d)\ge1/3$.

If $c>0$, put $u=z+c$ and $g(u)=-P'(u)/P(u)=
m(u-1)/(u(m-u))$. Concavity gives $P(z)\le P(u)(1+cg(u))$.
For $m=3,4$ take $t=0$, since $u\le 5/3-1/n<3/2$ and
$cg(u)\le (1/6)(2/3)<1/8$. For $m\ge5$ take $t=1/8$.
Weight by $P(u)$ on the translated interval and denote the
resulting mean by $\nu$. Truncation to a rightward translate
increases the mean, so $\nu\ge b$. On $(0,5/3]$, $g$ is concave
and $R$ convex. Thus by Jensen it suffices that
$7/8+R(\nu)/8>(8/9)(1+cg(\nu))$, or
\[
 7/16+(9\nu/16-8c)g(\nu)>0.
\]
This follows from $\nu\ge b$, $c\le1/9$, and
$-6/25\le g(\nu)\le3/5$, separating $\nu\le1$ and $\nu\ge1$.

Finally, suppose $c<-Dy$. At fixed center enlarge the slope
until the left endpoint is $3y/5$. The right endpoint is then
at most $bx-Dy\le23/15-4/(3n)$, so $t=0$ applies.
By concavity in the slope about this left endpoint we need
only check slopes $b$ and $3/5$. The former was handled with $d=Dy$
(the same proof works up to $23/15$ for $m\ge5$).
For the latter $P(3s/5)/P(bs)$ is increasing and convex in $s$,
as a constant times a positive integral power of
$(1-3s/(5m))/(1-s/n)$. Hence its weighted mean is at least
$P(3/5)/P(b)$ by $\E_*s\ge1$. This finishes the proof.
\end{proof}

\subsection{Intervals that reach the second threshold}
Assume $n\ge4$, $r=2$, and write $S=(x+y)/2$. We next prove $V>(8/9)H$ if $y\le1$, $x\ge5/3$, or if $y\le6/5$, $x\ge2$.
Write $B_b(s)=(1-s/b)^{b-1}(1+s-s/b)$ for the binomial probability
of at most one success, with $B_\infty(s)=(1+s)\e^{-s}$.
On $1\le s\le2$, $-B_b'$ decreases in $b$ and is at least
$(1+1/(2b))\psi_1(s)$, since
\[
 \log\frac{-B_b'(s)}{\psi_1(s)}
 =\sum_{i\ge1}b^{-i}\left(\frac{2s^i-1}{i}-\frac{s^{i+1}}{i+1}\right)
\]
has coefficients increasing in $s$. Also $B_b(s)$ increases in $b\ge2$
for $6/5\le s\le2$. Indeed for $z=s/b$ the sign of
$\partial_b\log B_b$ is that of
\[
 (1+s-z)\sum_{i\ge0}\frac{z^i}{(i+1)(i+2)}-1
 =\frac{s-1}2+\frac{s-2}6z+\sum_{i\ge2}\frac{(is-2)z^i}{i(i+1)(i+2)}>0,
\]
using $z\le s/2$. Endpoint cases follow by continuity.

For $x\ge2$ Hoeffding gives the correct upper tail at $x$.
For $1\le y\le6/5$ the fixed-mean reduction bounds the opposite
tail loss by $\max_{2\le b\le n}(B_n(y)-B_b(y))$,
since one certain success gives failure probability at least
$2-y\ge B_2(y)$. This maximum is at most
$B_\infty(6/5)-B_2(6/5)<.023$, whereas
$H\ge B_\infty(6/5)-B_\infty(2)>.25$.
For $y\le1$ Hoeffding applies at $y$. When $5/3\le x\le2$ the
only possible upper loss comes from one certain success. By AM--GM
it is at most
\[
 (1-x/n)^{n-1}[E_{n-1}-1-(1-1/n)x]_+
 \le \e^{-5/3+5/(18n)}
 [\e-8/3+(5/3-\e/2)/n].
\]
Here $E_{n-1}\le\e(1-1/(2n))$, and the logarithmic series for
$(1-5/(3n))^{n-1}$ has nonpositive terms beyond the linear term
in $1/n$. Dividing by $1+1/(2n)$, the right side is largest at
$n=4$, where the quotient is less than
$[B_\infty(1)-B_\infty(5/3)]/9$. Thus the loss is less than $H/9$.

\subsection{Large midpoints and four coordinates}

\paragraph{The second threshold with large midpoint and gap.}
We claim $V>(8/9)H$ if $S\ge1.9$, $y\ge1.2$, $\Delta\ge1$.
For $x\le3$ adjoin a common bit of mean $3-x$ and use Hoeffding at
threshold three. Then
\[
 V\ge\int_0^\Delta b_{n,2}((3-t)/(n+1))\dd t .
\]
For $x\ge3$ Hoeffding already gives the pooled third threshold.
Its ratio to $H$ increases with the endpoints, so we may bound the
ratio at $[1.2,3]$, where the preceding argument still applies.

First take $1\le\Delta\le1.4$. With $K=(1-1/n)\e^2(1-2/n)^{n-2}$
we have $\chi\le K\psi_1$ by maximizing the ratio. Thus
$H\le KJ(\Delta)$, where
$J(u)=\int_{1.9-u/2}^{1.9+u/2}\psi_1(s)\dd s$. For $z=1/(n-2)$,
\begin{align*}
 \frac{b_{n,2}((3-t)/(n+1))}{K\psi_2(3-t)}
 &=\e(n/(n+1))^n\e^{-t}(1+tz)^{1/z}\\
 &\ge1+\frac{z/2}{1+8z/3}-\frac{zt^2}2
 +\frac{z^2t^3/3}{1+21z/20}=:P_z(t).
\end{align*}
Indeed the logarithm equals
$\int_0^1 uz/(1+(2+u)z)\dd u-zt^2/2+
z^2\int_0^t u^2/(1+uz)\dd u$. Apply Jensen to the two reciprocals,
using $3t/4\le21/20$.

It remains to show
$D_z(u)=\int_0^u\psi_2(3-t)P_z(t)\dd t-(8/9)J(u)>0$.
This is concave in $0\le z\le1/2$, since the weighted mean of
$t^3$ is at most $.72$ by integration at $u=1.4$, and
$\frac23(.72)((1+8z/3)/(1+21z/20))^3<8/3$.
On $[1,1.4]$ we have $-.02\le J''\le0$, $J'\le.282$,
$\psi_2(3-u)\ge.258$ and $P'_{1/2}(u)\le-.33$.
Thus $D_0$ increases and $D_{1/2}$ is concave, since
$\psi_2(3-u)$ decreases and $P_{1/2}(u)>0$.
Direct integration gives $D_0(1)>.001$, $D_{1/2}(1)>.01$,
$D_{1/2}(1.4)>.0006$.

Finally for $1.4\le\Delta\le1.8$ bound $H$ by shifting the interval
to $[1.2,1.2+\Delta]$. This increases the integral since the
right endpoint kernel is smaller than the left one. Indeed $\chi(2.6)/\chi(1.2)\le(13/6)\e^{-1}<1$.
Starting from $\Delta=1.4$, the ratio of the incremental integrands is
\[
 \left(\frac n{n+1}\right)^n\frac{(3-t)^2}{2(1.2+t)}
 \left(\frac{n-2+t}{n-1.2-t}\right)^{n-2}
 \ge\frac{(3-t)^2}{2(1.2+t)}\e^{(5/6)(2t-.8)-1}>8/9,
\]
using $\log(1+w)\ge2w/(2+w)$ and log concavity in $t$ on $[1.4,1.8]$.

For $n=4$ and $w_i\le1/2$ we use a second estimate.

\begin{equation}\label{fourcut}
 V/\Delta\ge3/8-u^2/8+v^2/2-\Delta^2/128,\qquad
 u=2-S,\quad v=1/2-\alpha.
\end{equation}
Indeed take $Y=Y_z$ at a uniform time $z$. Averaging ranks two
and three in \eqref{deriv} gives $[9/4-\E(Y-3/2)^2]/4$ since
$Y\in\{0,1,2,3\}$. On expanding the square, each pair $i,j$
survives deletion with probability $1-w_i-w_j$. Hence
\[
 \E(Y-3/2)^2=3/4+u^2-2uv-\sum_i(1-2w_i)(r_i-1/2)^2
             +\tfrac12\Delta^2\sum_{i<j<k}w_iw_jw_k .
\]
Since $\sum(1-2w_i)=2$, the subtracted sum is at least
$(2v-u)^2/2$ by Cauchy--Schwarz.
The last sum is at most $1/16$ by pairwise averaging.

\paragraph{Four coordinates.}
Suppose $r=2$, $n=4$. Write $S=(x+y)/2$, $d=\Delta/2$,
$u=2-S$, $v=1/2-\sum w_i r_i$, and $\eta=u-v$, so the deletion
mean runs uniformly over $[\mu-\delta,\mu+\delta]$ with
$\mu=1.5-\eta$, $\delta=d(1-\sum w_i^2)\le.75d$. We have $0\le u\le1$
by activity (the second mass is symmetric about two and the first
mass at $1+t$ exceeds that at $1-t$ for $0<t\le1$).
The preceding reductions give $d\le.7$.
The target is
\[
 C=\tfrac89\gamma=\tfrac13+u/6-u^2/12-u^3/24-(2+3u)d^2/72
 \le32/81-d^2/18+d^4/320.
\]
Indeed at $d=0$ the deficit from $32/81$ is at least
$5(u-2/3)^2/36$, so complete the square.

Suppose $V/\Delta\le C$. Then $w_i\le32/81<1/2$ and \eqref{fourcut} gives
\[
 u^3+11u^2-4u+1-24u\eta+12\eta^2+(u-1/12)d^2\le0 .
\]
Necessarily $u>.23$ by completing the square in $\eta$, and
$\eta>.145+d^2/20$. Indeed otherwise replace $u^3$ by $.23u^2$
and $\eta$ by $.145+d^2/20<u$, decreasing the left side. The
result is positive, since
$44.92[1+12(.145+d^2/20)^2-d^2/12]>(7.48+.2d^2)^2$.

For a deletion sum of mean $z$, the probability of at least two
successes is at most $z^2/3$ by counting pairs. Thus averaging
indices zero and one gives $V/\Delta\ge1/2-\mu^2/6-d^2/32$,
enough if $\mu\le.79$. Otherwise the probability of one success
is at least
\[
 \min\{z(1-z/3)^2,z(1-z/2)\}
 =z(1-z/3)^2-z^2(z-1.5)_+/9
\]
by the fixed-mean reduction, since $0\le z\le1.88$.
This is concave, so it suffices to average at $\delta=.75d$
and $\mu=.79$ or $1.355-d^2/20$.
The average equals
\[
 \mu(1-\mu/3)^2-(2-\mu)d^2/16
 -\frac{b^2(9+8b+2b^2)}{108d},\quad b=(\mu+.75d-1.5)_+ .
\]
At the first endpoint $b=0$. At the second,
$b\le(.7d-.1325)_+$ by tangency and $b\le.356$. Hence
$b^2/d^3\le4(.7)^3/(27\cdot.1325)<.384$ and the last term costs at
most $.0431d^2$. Since $\mu(1-\mu/3)^2\ge.407+.009d^2$ at both
endpoints, the average is at least $.407-.076d^2>C$, a contradiction.

\subsection{Both means between one and two}

\begin{proposition}
Suppose $n\ge5$ and threshold two is optimal. If
$1\le y<x\le2$, then $V>(8/9)H$.
\end{proposition}
\begin{proof}
As in the proof for $y\le1$, write $b=m/n$, $c=S/n-\alpha$,
use $P,P_t,Q_t,g,R$ from that proof, and suppose
$V/\Delta\le (8/9)\gamma$. In particular $w_i<2/5$.
We need two more ranges where the mixed test gives at least $P_t$.
\[
 \begin{array}{c|cc}
 t&2/9&2/7\\
 m\ge &4&4\\
 z\le &9/5&2 .
 \end{array}
\]
Check $(Q_t-P_t)/z$ at the indicated endpoint for degree four,
with equality in the second column there and strict inequality
at degree five. Again concavity and Lemma~\ref{adj} suffice.

In fact $n\alpha>A$, where $A=4/5$ for $m=4$ and $A=17/20$
for $m\ge5$. Retaining success $i$ with probability
$(1-5nr_i/12)_+$ gives a midpoint sum at most $3/5$, so
\[
 1-5n\alpha/12 \le (8/9)\gamma(1+3/(5m))^m
 \le(8/9)(1-1/m)^{m-1}(1+3/(5m))^m .
\]
Check directly for $4\le m\le6$ and use
$(1-1/m)^{m-1}\le(6/7)^6$ and $(1+3/(5m))^m\le\e^{3/5}$
thereafter.

Write $\mu=bS+c$ and $[l,h]=[by+c,bx+c]$ for the interval
enlarged to slope $b$, so $mc=\mu-n\alpha$.
For $c\le0$ and $h\le8/5$, the pure test suffices.
Indeed enlarge the slope only until the left endpoint reaches
$3y/5$ or the slope reaches $b$, whichever comes first.
In the former case the new right endpoint is at most
$3y/5+b(x-y)\le3/5+b\le8/5$.
The enlarged path $u=u(s)$ then satisfies $3s/5\le u\le bs$
in either case. Thus $P(u)>(8/9)P(bs)$ by concavity and the
increasing ratio $P(3s/5)/P(bs)$ for $s\ge1$.
For $3/2\le u\le8/5$ one also has
$Q_0(u)\ge(25/27)P(u)>(8/9)P(bs)$ since $P$ is decreasing there.
Indeed $P(u)\le u(1-u/4)^3$ by differentiating in $m$
and using $\log(1-z)\le-2z/(2-z)$.
This proves the claim by concavity of $\min(P,Q_0)$.

For the rest use the full enlarged interval. Some helpful bounds
for $m=4$ are $h\le9/5$ and $8c\le\mu$. To see this,
if $\mu>8/5$, then $S>44/25$ and
$\gamma\le P(bS)\le P(7/5)$ by concavity. The thinning inequality
above gives $n\alpha>9/10$. If $h>9/5$, then $c>1/5$ and
$S>9/5$, so $\mu>8/5$. Hence $S=nc+n\alpha>19/10$,
whence $\gamma\le P(3/2)$ and $n\alpha>1$, a contradiction.
Now $8c=2(\mu-n\alpha)\le\mu$ as claimed.
For $m\ge5$, $8c\le\mu$ follows from $mc\le\mu-17/20$, $\mu\le2$.

For $c>0$ and $h\le3/2$, take $t=0$.
Here $c\le(3/2-4/5)/4$ and $g(u)\le 8/15$, so $cg(u)<1/8$.
For $3/2\le h\le9/5$, take $t=2/9$. Write bars for uniform
averages in $u\in[l,h]$. We have $\overline{P'}\le0$.
Indeed $l\ge4/5$ if $c\ge0$ and $P(4/5)\ge P(3/2)$.
If $c<0$ then $h>8/5$, $l\ge h-1$ and
$P(3/5)\ge P(8/5)$. Both comparisons follow from
$\log(1-z)\le-2z/(2-z)$.
Since $P'$ decreases, $\overline{uP'}<\mu\overline{P'}$.
Consequently
\[
 9\overline{P_{2/9}}=8\overline P-\overline{uP'}
 >8(\overline P-c\overline{P'})\ge8\gamma
\]
by concavity.

Finally let $h>9/5$, so $m\ge5$, and take $t=2/7$.
Weight the interval $[l,h]$ by $P$ and denote its mean by $\nu$.
Since $g(u)\le K=m/(2(m-2))$, the mean is at least that for
density proportional to $\e^{-Ku}$ on the same interval by
monotone likelihood ratio. Thus
\[
 \nu\ge\mu-K(h-l)^2/12\ge\mu-1/20
 \ge5/4+1/(2n)
\]
by $\coth z\le1/z+z/3$ for $z>0$ (multiply by $z\sinh z$
and compare series) and $h-l\le b$.
For $c\le0$ the argument using $\overline{P'}\le0$ gives $\gamma\le\overline P$,
so replace $c$ by zero below. For $c>0$ use the tangent bound
$\gamma\le\overline P-c\overline{P'}$.
Since $0\le c\le2/5$, the function
$(9u-56c)g(u)=18R(u)-9-56cg(u)$ is convex. Indeed the variable terms
are $(m-1)(9m-56c)/(m-u)+56c/u$. Thus Jensen reduces
the claim to
\[
 (9\nu-56c)g(\nu)>2.
\]
Since $mc\le\nu-4/5$, it suffices to check
\[
 m\nu(9\nu-11)-54\nu^2+504\nu/5-224/5>0 .
\]
This increases in $\nu$ over $[5/4,2]$. At
$\nu=5/4+1/(2n)$ the left side times $80n^2$ is
$25w^3+631w^2+3224w+768$ with $w=m-5$.
\end{proof}

\subsection{The remaining intervals}

\paragraph{A concave two-index response.}
Let $m=n-1\ge4$. Define $W_m(u)=u(1-u/m)^{m-2}(5+u-6u/m)/7$.
For a sum $Z$ of $m$ independent Bernoulli variables with
mean $u\in[0,3]$,
\[
 \frac{5\Prob(Z=1)+2\Prob(Z=2)}7\ge L_m(u):=
 \begin{cases}
 W_m(u),&0\le u\le2,\\
 W_m(2)(3-u),&2\le u\le3,
 \end{cases}
\]
For $u\le2$ this is the preceding $t=2/7$ comparison, since $W_m=P_{2/7}$.
For $2\le u\le3$ minimize the difference from the affine bound over
this whole slab. A fractional parameter at an interior mean can
move to an endpoint of its feasible interval without increasing
the difference by multiaffinity. Thus it suffices to check the
two integer means. Finally $L_m$ is concave. Indeed $W_m''$ has the
sign of $(m-6)u^2+(m+14)u-8m<0$ on $[0,2]$, and
$W_m'(2)\ge-W_m(2)$.

\paragraph{The remaining second thresholds.}
Suppose $n\ge5$, $y\ge1.2$, $x\ge2$, $d=\Delta/2$.
We may assume $1.6\le S\le2.05$, $d\le S-1.2$ with $d\le.5$
if $S\ge1.9$. Indeed the preceding reductions suffice except for
the upper endpoint in $S$. If $S\ge2$, rank-two activity implies
$\log((S+d)/(S-d))\ge d$, so
$S\le d\coth(d/2)\le2+d^2/6$.
Suppose $V/\Delta\le C=(8/9)\gamma$. Recall $K=(1-1/n)\e^2(1-2/n)^{n-2}$.
Write $\mu=S-\alpha$, $\alpha=\sum w_i r_i$. Then
\[
 \begin{array}{ll}
 .645S\le\mu\le S-.96/n &(n=5,6),\\
 .66S\le\mu\le S-1/n &(n\ge7).
 \end{array}
\]
Indeed $w_i\le C$, and retaining successes with probabilities
$(1-nr_i/2)_+$ keeps gap fraction at least $1-n\alpha/2$ and
midpoint sum at most $(n-1)/(2n)$. For the latter, each retained
mean is at most $1/(2n)$, and if none is discarded the sum is at
most $S-S^2/2$. Thus the midpoint test gives
$1-n\alpha/2\le C(1+1/(2n))^{n-1}$.
For $5\le n\le8$ the average defining $C$ is largest at
$[1.2,2]$, since $\chi$ is unimodal and both its average on this interval and
$\chi(2)$ are smaller than $\chi(1.2)$.
Here $C(1+1/(2n))^{n-1}$ is bounded respectively by
$.5156,.5044,.4975,.4928$. For $n\ge9$ use
$C\le.2867K$ as proved below. The product
$K(1+1/(2n))^{n-1}$ decreases with $n$ by logarithmic differentiation
in $1/n$ (the contributions are at least $1$ and $-5/8$ respectively),
so check $n=9$, giving less than $.4997$.

By concavity of $L_m$ the deletion bound gives
\[
 V/\Delta\ge B(\mu,d):=\tfrac12\int_{-1}^1L_m(\mu+tmd/n)\dd t,
\]
since the actual half-width is at most $md/n$.
Consider first $n=5,6$. Then
\[
 C\le T:=c-.119(S-1.6)-.016(d-.4),\qquad
 c=.356\ (n=5),\quad c=.343\ (n=6).
\]
Indeed $C$ is concave on the convex hull of
$(1.6,.4),(1.9,.7),(2.05,.5),(2.05,0),(2,0)$, which contains
the region. Its second directional derivatives have the sign of
the mean of $S+td-2n/(n-1)$ weighted by
$(a+bt)^2(1-(S+td)/n)^{n-4}$ for a direction $(a,b)\ne(0,0)$. The weighted mean of $t$ is at most
$1/\sqrt3$ by removing the decreasing factor and integration.
Now $S+d/\sqrt3<2.4$. At $(1.77,.29)$ the tangent plane to $C$
lies below $T$ by more than $.0003$ at the five vertices.
Since $B$ is concave, compare $B$ with $T$ at the same vertices
and the two endpoints for $\mu$. Direct polynomial integration
gives $B-T>.0008$ for $n=5$ and $B-T>.0023$ for $n=6$.
The smallest values occur at $(1.6,.4)$ with the lower endpoint
and $(2.05,.5)$ with the upper endpoint, respectively.

For $n\ge7$ we have
\[
 C/K\le T:=.2867-.1115(S-1.6).
\]
Indeed $\chi\le K\psi_1$ as above. Averaging $\psi_1$ and expanding
in $d$ gives $C/K\le(8/9)\e^{-S}(S+(S-2)d^2/6)$, since all higher
terms are negative. For $S\le2$ put $d=2-S$ in this upper bound.
The result is concave with tangent at $1.76$ below $T$. For $S\ge2$
put $d=.5$ and compare values and slopes at two.
As $B$ decreases in $d$, use $d=S-1.2$ up to $S=1.9$ and $d=.5$
thereafter. Concavity reduces $B/K>T$ to
$(S,d)=(1.6,.4),(1.9,.7),(2.05,.5)$ and both endpoints of $\mu$.

Here are algebraic details of these six endpoint comparisons.
Set $z=1/m$, $u=(a+bz)/(1+z)$, $R=2-a-bz$, and
$G(u)=\e^{-2}(1+Rz/(1-z))^{(1-z)/z}$. A decreasing primitive
$A'=-L_m/K$ is given by
\begin{align*}
 A(u)&=G(u)\big((1-zu)^2+(1+z)u(1-zu)+(1+z)u^2/7\big)
 &&(u\le2),\\
 A(u)&=A(2)-G(2)\frac{(1+z)(7-12z)}{7(1-2z)}
                    [1-(3-u)^2] &&(u\ge2).
\end{align*}
Here $G(2)$ uses $a=b=2$.
\paragraph{Polynomial bounds.} We bound only the exponential factor by polynomials. In the following table $l,h$ are
the lower and upper endpoints of the interval in $B$, and
$h_*=\min(h,2)$. Each pair in a column headed $l$ or $h_*$
gives $(a,b)$ in $u=(a+bz)/(1+z)$. The columns headed $c$ and
$(C,D)$ give lower and upper bounds respectively.
\[
\begin{array}{c|c|cc|cc|c}
 S&\mu& l& c & h_* &(C,D)&\eta\\ \hline
 1.6&.66S&(.656,1.056)&2.576&(1.456,1.056)&(1.205,.9)&.0018\\
 1.6&S-1/n&(1.2,.6)&.665&(2,.6)&(.18,.216)&.00011\\
 1.9&.66S&(.554,1.254)&3.402&(1.954,1.254)&(.845,.9)&.047\\
 1.9&S-1/n&(1.2,.9)&1.122&(2,2)&(2,3)&.00037\\
 2.05&.66S&(.853,1.353)&2.701&(1.853,1.353)&(1.12,.9)&.059\\
 2.05&S-1/n&(1.55,1.05)&.908&(2,2)&(2,3)&.0021
\end{array}
\]
Specifically, for $L=-b-(2-a)^2/2$ the bounds are
\[
 G(l)\ge\e^{-a}(1+Lz+cz^2),\qquad
 G(h_*)\le\e^{-a}(1+Lz+Cz^2-Dz^3),
\]
where $a,b,L$ are evaluated at the endpoint in question.
Here is a sign check for these interpolants. Put
$J=1+(1-a)z-bz^2$, let $f$ be the polynomial in parentheses,
and write
\[
 H_0=z\log(\e^aG/f)=(1-z)\log(J/(1-z))+(a-2)z-z\log f.
\]
Both $J,f$ are positive on $[0,1/6]$ by inspection.
We have $H_0(0)=H_0'(0)=0$. At $z=1/6$ the required signs
follow by substituting
$\e^a G=\e^{a-2}(6J/5)^5$ (the absolute differences from $f$
exceed $5\cdot10^{-6}$).
For the interior, the numerator $(1-z)J^2 f^2 H_0''$ is
\[
 f^2\big[(1-z)^2(JJ''-J'^2)-2(1-z)JJ'-J^2\big]
 -(1-z)J^2\big[2ff'+z(ff''-f'^2)\big].
\]
Substitute $z=1/(6+w)$ and clear powers of $6+w$.
In descending order and ignoring zeros, the coefficients for
each lower bound consist of four positive then four negative
ones. For the upper bounds they are all negative except when
$(a,b)=(2,2)$, when five negatives are followed by four
positives. These signs follow by multiplying the displayed
quadratics and cubics. Thus as $z$ increases, $H_0''$ can change
sign at most once, from the required sign to the opposite sign.
The initial conditions and the value at $1/6$ imply the required
sign of $H_0$ throughout.

Finally use these bounds in $A(l)-A(h)-2dT/(1+z)$, rounding
$\e^{-a}$ down for $l$ and up for $h_*$ to multiples of $10^{-6}$.
For $h>2$ combine the two terms multiplying $G(2)$ first.
Their combined coefficient is positive, since $h\le2.6$ and
$(1+z)(7-12z)/(7(1-2z))\le5/4$ while
$(1-2z)^2+2(1+z)(1-2z)+4(1+z)/7>2$.
Multiply the resulting lower bound by $(1+z)^2$, and also
by $1-2z$ if $h>2$. The polynomial $P$ has degree at most
$N=6$ or $7$, respectively. In each row the final column
$\eta$ is a strict lower bound for all the coefficients
\[
 \sum_{i=0}^q [z^i]P\,
 \frac{\binom qi}{6^i\binom Ni},\qquad 0\le q\le N.
\]
This is direct multiplication. Equivalently these are the
coefficients of $(6+w)^NP(1/(6+w))$ at $w^{N-q}$ divided by
$6^q\binom Nq$. They prove positivity throughout the interval
and finish the contradiction.

We have covered both extreme thresholds, all interior ranks with
$\min(k,j)\ge2$, and the second threshold and its reflection.
This proves Theorem~\ref{P}.

\section{Stability and exact minimization at small means}\label{stability}

The test supported on the empty set and singletons has two further
uses. At the lower law it identifies all nearly extremal pairs for
the first threshold. At a suitable upper law it gives the unique
closest product with a prescribed larger mean count.

\subsection{Stability at the extreme thresholds}

Fix $n\ge2$ and suppose $x>y$ with $y<1$. Order the coordinates so that
$q_1\le\cdots\le q_n$. Return to the notation of Section~\ref{outer},
with $k=n-1$, $a=q_1$, $s_i=(q_i-a)/(1-a)$, $z=\sum_i s_i$ and
$D=1-\sum_i q_i s_i$. Write $T_w=\prod_i(1-w_i)$ and set
\[
 t=z_n/k,\qquad q^*=(0,t,\ldots,t),\qquad
 \lambda=(p-q)/\Delta,
\]
\[
 L(q)=\frac{\big((1-a)(1-y+a),q_2(1-q_2),\ldots,q_n(1-q_n)\big)}
 {(1-a)D}.
\]

\begin{proposition}\label{stabletail}
Suppose threshold one is optimal. Then $E=V/H-\rho_n$ tends to zero
if and only if $(\Delta,q,\lambda)\to(0,q^*,L(q^*))$.
More precisely, near this limit,
\[
 E\asymp_n\Delta+a+\|q-q^*\|^2+\|\lambda-L(q)\|.
\]
The last threshold has the reflected description.
\end{proposition}
\begin{proof}
Optimality implies $y<1$ since $s(1-s/n)^k$ decreases above one.
First suppose $p\ge q$ coordinatewise and $E$ is small.
The unique nondegenerate minimum of $R_n$ gives $(z-z_n)^2=O_n(E)$.
Each multiplicative gain in the proof of Theorem~\ref{exact}
is at most $1+E/\rho_n$. With $\delta=\Delta/(1-a)$, we have
\[
 \frac{g(\delta/n)}{g(\delta/(n-z))}-1
 \ge\frac{\delta z}{n^2(n-z)},\qquad
 \frac{1-\sum_i s_i^2}{D}-1\ge a z(1-z).
\]
Indeed $-g'(v)\ge k\int_0^1 u(1-u)^{k-1}\dd u=1/n$ for $0\le v\le1$,
and $z-\sum_i s_i^2\ge z(1-z)$. In the pair averaging step the
logarithmic derivative in $w^2$ is at least $(1-z)^2$. Averaging
$v\pm w$ decreases the sum of squares by $2w^2$. Repeatedly averaging
the largest and smallest entries among $s_2,\ldots,s_n$ brings them
to their common mean. Thus the logarithm of the gain from unequal
entries is at least $(1-z)^2\sum_{i>1}(s_i-z/k)^2/2$.
Since $z_n\in(0,1)$, this proves
$\Delta+a+\|q-q^*\|^2=O_n(E)$.

Write $\beta=\sum_i\lambda_i/(1-q_i)$. On each singleton $i>1$
the test stays bounded away from zero and one. Its slack from
optimality is at most $EH\le E\Delta$, so the absolute difference
of the two masses at that singleton is $O_n(E\Delta)$.
Dividing by $\Delta$ and expanding at $q$ gives
\[
 \frac{T_q}{(1-q_i)^2}
 \big[\lambda_i-q_i(1-q_i)\beta\big]=O_n(E).
\]
Substitution in the definition of $\beta$ gives
$\lambda_1=(1-a)(1-y+a)\beta+O_n(E)$, and summing the coordinates
now gives $\lambda=L(q)+O_n(E)$. For unordered pairs the channel
reduction preserves $q,\Delta,H$ and cannot increase $E$. Since all
entries of $L(q^*)$ are positive, the reduced gap fractions must
all be positive for small $E$. This forces the channel to be the identity.

Conversely, in direction $L(q)$ one has $\beta=1/[(1-a)D]$.
The singleton derivatives vanish except for the first, which is
positive since $1-y>0$. Adding a success increases the logarithmic
derivative of an atom, so only the empty mass decreases to first
order (use continuity at $a=0$). Taylor expansion of the finitely
many masses gives
\[
 V/H=\frac{T_q}{(1-a)D(1-y/n)^k}
      +O_n(\Delta+\|\lambda-L(q)\|).
\]
On the face $q_1=0$ the smooth main term has a stationary minimum
$\rho_n$ at $q^*$ by the averaging argument. Varying $q_1$ costs
$O_n(a)$, proving the reverse estimate.
\end{proof}

\subsection{Prescribing the lower law}

\begin{proposition}\label{opt}
Fix $q\in[0,1]^n$ with $y=\sum_iq_i<x\le1$. Among all
$w\in[0,1]^n$ with $\sum_i w_i=x$, the unique minimizer of
$\TV(P_w,P_q)$ is given by
\[
 p_i=\max\{h,u_i(c)\},\qquad
 u_i(c)=\frac{cq_i}{1+(c-1)q_i},\qquad
 \sum_i p_i=x,\qquad cT_p=T_q,
\]
where $c>1$ and $h>\min_i u_i(c)$. The minimum is $T_q(1-1/c)$.
\end{proposition}
\begin{proof}
Starting at $c=1$, while $\sum_i u_i(c)<x$, the sum constraint
determines $h$ uniquely and continuously. Initially $T_p<T_q$.
At the first $c$ with $\sum_i u_i(c)=x$ the limiting vector is
$u(c)$, and
\[
 \frac{cT_p}{T_q}=\frac c{\prod_i(1+(c-1)q_i)}>1,
\]
since the logarithm of the right side has derivative
$(1-\sum_i u_i(c))/c>0$ before that point.
If there is no finite endpoint, either $q=0$, giving
$cT_p/T_q\to\infty$, or $x=1$ and only one $q_i$ is positive,
giving $cT_p/T_q\to1/y>1$. Thus a solution exists.

Every nonempty atom gains mass or ties, since positive odds
increase by a factor at least $c$ and $T_p=T_q/c$.
Singletons with $p_i>h$ tie. Hence the sparse test $f$ of
Section~\ref{outer}, now built at $p$, attains
$\E_q f-\E_p f=T_q-T_p$. To show it certifies optimality against
every competitor, put $F(w)=\E_w f$, $f_i=f(\{i\})$ and here set
$s_i=(p_i-h)/(1-h)$, $D=1-\sum_i p_i s_i$. Then
\[
 b=1-\sum_i f_i=(1-\sum_i s_i)/D>0
\]
since $x\le1$ and $h>0$. With $v_i=\sqrt{f_i/b}$ we have
\[
 F(w)=b\det\big(\operatorname{diag}(1-w_i)+vv^{\mathsf T}\big),
 \qquad \partial_i F(p)=-\frac{T_p}{(1-h)D}.
\]
Both identities follow from $F(w)=T_w(1+\sum_i f_iw_i/(1-w_i))$
in the interior by expanding the determinant and differentiating.
The determinant formula extends to the boundary by continuity.
Where the matrix is positive definite, $\log F$ is strictly concave
by strict concavity of $\log\det$ on positive definite matrices.
Indeed along a nonconstant line a congruence reduces the latter
function to a constant plus a sum of logarithms of positive affine
functions, at least one nonconstant. The equal partial derivatives
therefore give a unique maximum at $p$ on the simplex, since
singular matrices give zero. Thus
\[
 \TV(P_w,P_q)\ge F(q)-F(w)\ge F(q)-F(p)=T_q-T_p
\]
with equality only for $w=p$. This also determines $h=\min_i p_i$
and $c=T_q/T_p$ uniquely.
\end{proof}

\subsection{Prescribing both means}

\begin{corollary}\label{both}
Fix $0\le y<x\le1$. Among all pairs with mean counts $y,x$,
every minimizer of $V$ has, up to simultaneous permutation,
\[
 q=(\underbrace{b,\ldots,b}_{\ell},a,0,\ldots,0),\qquad
 0\le\ell<n,\quad 0\le a\le b,\quad \ell b+a=y .
\]
The upper law is given by Proposition~\ref{opt}.
\end{corollary}
\begin{proof}
Fix $x$ and let $m(q)$ be the preceding minimum on $\sum_i q_i<x$.
Write $F_q$ for the corresponding test expectation.
The optimizer varies continuously by compactness and uniqueness,
and so does the test by its formula. The inequalities
\[
 F_q(q')-F_q(q)\le m(q')-m(q)\le F_{q'}(q')-F_{q'}(q)
\]
follow by using each test at the other lower law. Thus on positive
coordinates $\nabla m(q)=\nabla F_q(q)$, differentiating the right
side with the test held fixed. At a minimum on $\sum_i q_i=y$
all these partial derivatives agree.

Write $r=c-1$ and $d=(1-h)D$, with $D$ evaluated at $p$.
If $u_i(c),u_j(c)\ge h$, then $1-q_i=c(1-p_i)/(c-rp_i)$ and
similarly for $j$. Using $F_q(q)=T_p(r+1/D)$ in
$\partial_i F_q(q)=-F_q(q)/(1-q_i)+T_q f_i/(1-q_i)^2$ gives
\[
 \partial_i m-\partial_j m=\frac{T_p r(p_i-p_j)}{cd}
 \left[2+r(1+h-p_i-p_j)-\frac{d}{(1-p_i)(1-p_j)}\right].
\]
The bracket is positive since
$d=1-\sum_i p_i^2-h(1-x)\le1-p_i^2-p_j^2\le2(1-p_i)(1-p_j)$
and $p_i+p_j\le1$. Thus the $\ell$ coordinates with $u_i(c)\ge h$
all have the same $q_i=b$.

At most one positive $q_i$ has $u_i(c)<h$. Otherwise move two
such entries slightly farther apart at fixed sum, decreasing $T_q$
while keeping $p$ fixed. Their singleton inequalities were strict.
All other singleton masses under $q$ can only decrease, and all
larger atoms had strict slack by the odds comparison.
Thus the distance $T_q-T_p$ decreases, a contradiction.
\end{proof}

\begin{corollary}[Finite list]\label{finite}
Besides lower laws constant on their support, at most $3n$ values
of $b$ per multiplicity $\ell$ need be considered in
Corollary~\ref{both}. They are roots of explicit univariate
polynomials.
\end{corollary}
\begin{proof}
Suppose $\ell\ge1$ and $b>a>0$. Put $k=n-\ell$.
The upper parameters are $\ell$ copies of $r$ and $k$ copies
of $h=(x-\ell r)/k$. In fact $r>h$, since otherwise the test
is the empty-set indicator and the equal partial derivatives
$-T_q/(1-q_i)$ on positive coordinates force $a=b$.
Thus the two groups persist locally as $b$ varies, with
$a=y-\ell b$. Put
\[
 G(r)=(1-r)^{\ell-1}(1-h)^k,\qquad
 B(b)=(1-b)^{\ell-1}(1-a).
\]
The singleton tie and the attained minimum give
\[
 rG(r)=bB(b),\qquad m(q)=B(b)-G(r).
\]
Both derivatives $G',B'$ are positive since
$G'/G=(1-\ell r+(\ell-1)h)/((1-r)(1-h))$ and similarly for $B$.
Differentiating along the tie, stationarity of $m$ gives
$r+G/G'=b+B/B'$, or
\[
 \frac{(1-r)(r-h)}{1-\ell r+(\ell-1)h}
 =\frac{(1-b)(b-a)}{1-\ell b+(\ell-1)a}.
\]
If $\ell=k=1$, then $r-b=h-a=(x-y)/2=:d$,
contradicting $r(1-h)-b(1-a)=d(1-y-d)>0$.

Otherwise denote by $P,Q$ the tie and cross-multiplied stationarity
polynomials. Take the determinant of the coefficient rows in $r$
of $P,rP$ and $Q,rQ,\ldots,r^{n-1}Q$. It vanishes at a common root.
Its degree in $b$ is at most the sum of the row total degrees
minus the sum of the column exponents,
\[
 n+(n+1)+\sum_{i=0}^{n-1}(3+i)-\sum_{i=0}^{n+1}i=3n.
\]
Each candidate $b$ determines at most one admissible $r$ by strict
increase of $rG(r)$.

To see that the determinant is nonzero as a polynomial, suppose
it vanishes for arbitrarily large real $b$. Then $P,Q$ have degrees
$n,2$ in $r$ and have a common complex root. Indeed otherwise a
row dependence $AP+B_0Q=0$ would imply $P\mid B_0$ with
$\deg B_0<n$. The tie forces $|r|\asymp b^{(\ell+1)/n}$.
Both fractions in the stationarity equation grow linearly
in their respective variables, forcing $n=\ell+1$. Now $k=1$,
and expansion of the left fraction gives
\[
 \frac{\ell+1}{\ell^2}r-\frac{(\ell+1)(\ell^2-1)+x}{\ell^4}+O(1/r).
\]
The right fraction has $b,y$ in place of $r,x$, so
$r-b\to(x-y)/(\ell^2(\ell+1))$. But
\[
 (-1)^{\ell-1}rG(r)=\ell r^{\ell+1}
   +[1-x-\ell(\ell-1)]r^\ell+O(r^{\ell-1}),
\]
and the analogous expansion for $bB(b)$ gives
$r-b\to(x-y)/(\ell(\ell+1))$. These limits are incompatible
since $\ell>1$.
\end{proof}

\paragraph{Acknowledgment.}
I thank Aryeh Kontorovich for sharing the manuscript \cite{KR}.
\mbox{OpenAI}'s ChatGPT and Codex assisted substantially with proof
discovery, algebraic checks, auditing and writing. The arguments
use explicit inequalities and polynomial identities. No numerical
search or subdivision certificate is needed.

\clearpage
\begingroup\small\raggedright

\endgroup
\end{document}